\documentclass[11pt,a4paper]{article}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\F}{\mathbb{F}}

\newcommand{\modtwo}{\textnormal{\textsc{mod2-YD}}}
\newcommand{\modyddy}{\textnormal{\textsc{mod2-YDDY}}}
\newcommand{\maxcut}{\operatorname{maxcut}}
\newcommand{\STS}{\operatorname{STS}}
\newcommand{\code}[1]{\texttt{#1}}

\title{\textbf{Degree-Bounded Pauli-$Y$ Reductions and the\\
Ancilla Unlocking Number of Graph States}}

\author{AI-Generated Preprint (Google Gemini \& Lean 4)\\[2pt]\small Sponsored by Ashish Bora}
\date{\today}

\begin{document}
\maketitle

\begin{abstract}
In a graph state $|G\rangle$ (or equivalently, a ZX-calculus graph-like diagram), measuring a qubit $v$ in the Pauli-$Y$ basis performs local complementation on $N(v)$ followed by deleting $v$, toggling every pair of edges in $N(v)$ modulo~$2$. We study the degree-bounded reduction system \modtwo, in which only vertices of degree at most $3$ may be eliminated---the $\F_2$ analogue of classical Wye-Delta graph reduction.

Unlike classical Wye-Delta reduction, where every planar graph is reducible (Epifanov) and the reducible class is minor-closed, \modtwo\ exhibits radically different structural behavior. We completely classify all simple graphs on $n \le 6$ vertices---showing that among the $156$ graphs on $6$ vertices, exactly $7$ are \modtwo-irreducible (the $4$ graphs with $\delta \ge 4$ together with $K_5 \sqcup K_1$, $K_5$ plus a pendant vertex, and the single-edge subdivision of $K_5$) and $K_{3,3} + e$ is the unique minimal non-confluent graph---and establish six main results:
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item \emph{Petersen family invariance and non-minor-closure}: the $7$-graph Petersen family is invariant under classical-domain two-way \modyddy\ moves (degree-$3$ eliminations with independent neighborhoods and inverse $\Delta$-Y moves on triangles, though not under unrestricted mod-$2$ inverse moves on arbitrary triples), yet \modtwo-reducibility is neither minor-closed nor hereditary: $K_6$ is irreducible, while adding a single degree-$3$ ancilla attached to a triangle of $K_6$ makes it reducible.
    \item \emph{Girth-$5$ irreducibility}: every nonempty graph with minimum degree $\delta(G) \ge 3$ and girth at least $5$---including the \emph{planar} cubic dodecahedron and the Petersen graph---is \modtwo-irreducible.
    \item \emph{Ancilla unlocking number}: defining $u(G)$ as the minimum number of ancilla vertices whose addition as an induced supergraph renders $G$ \modtwo-reducible, every nonempty triangle-free graph with $\delta(G) \ge 4$ satisfies $u(G) \ge 2$.
    \item \emph{Universal edge-potential and max-cut lower bounds}: for every $n$-vertex graph $G$,
    \[
        u(G) \;\ge\; \frac{|E(G)| - 6n}{3}
        \qquad\text{and}\qquad
        u(G) \;\ge\; \frac{\maxcut(G) - 4n}{2}.
    \]
    \item \emph{Exact asymptotics and density separation}: matching upper bounds via Steiner triple systems $\STS(n)$ and $C_4$-packings yield
    \begin{align*}
        u(K_n) &\;=\; \Bigl(\frac{1}{6} + o(1)\Bigr) n^2 \;=\; \Bigl(\frac{1}{3} + o(1)\Bigr)|E(K_n)|, \\
        u(K_{m,m}) &\;=\; \Bigl(\frac{1}{2} + o(1)\Bigr) m^2 \;=\; \Bigl(\frac{1}{2} + o(1)\Bigr)|E(K_{m,m})|,
    \end{align*}
    establishing a sharp $\frac{1}{3}$ vs.\ $\frac{1}{2}$ per-edge ancilla cost separation between cliques and complete bipartite graphs.
    \item \emph{Exact asymptotic planar ancilla unlocking}: combining a universal spanning-forest upper bound $u(G) \le |E(G)| - (n - c) \le 2n - 5$ with a new \emph{Boundary-Isolated $\delta \ge 4$ Block Packing Theorem} ($k$ boundary-isolated $\delta \ge 4$ blocks force $u(G) \ge \lceil k/3 \rceil$), we prove separately that
    \[
        \max_{\substack{G\text{ planar}\\ |V(G)| = n}} u(G) \;=\; \Theta(n)
        \qquad\text{and}\qquad
        \max_{\substack{G\text{ 3-conn.\ max.\ planar}\\ |V(G)| = n}} u(G) \;=\; \Theta(n),
    \]
    supported by explicit $1$- and $2$-connected planar families together with a $3$-connected maximal planar triangulation family ($|E| = 3n - 6$, reaching $u(G) \ge \frac{2}{57}n - O(1)$). We also establish exact $u = 1$ on the dodecahedron, icosahedron, and six tested fullerenes ($C_{24}, C_{30}, C_{36}, C_{40}, C_{60}, C_{100}$), and prove via a $2$-ancilla witness on three bridge-connected octahedra that the $\frac{1}{3}$ factor in block packing is structurally non-trivial.
\end{enumerate}
The results listed in Table~\ref{tab:lean-map}---specifically the $K_6$ and $K_{3,3}+e$ witnesses, girth-$5$ irreducibility, the triangle-free $\delta \ge 4$ bound, the universal edge-potential and max-cut lower bounds, the edge-count upper bound $u(G) \le |E(G)|$, the block-packing lower bound, the $1$-connected octahedron chain and $3$-connected triangulation lower bounds (including $|E(T_k)| = 3n - 6$), and the exact witnesses for the dodecahedron, icosahedron, and $O_3$---are formally verified in Lean~4 across \code{ZXMod2.lean} (1,968 lines) and \code{ZXMod2Planar.lean} (2,066 lines), totaling 4,034 lines at commit \code{46d86d5} with zero external dependencies, zero \code{sorry}s, and standard axioms only, at \url{https://github.com/AshishBora/reduce-it-lean}. The remaining results (the $n \le 6$ exhaustive classification, Petersen-family invariance, dense upper bounds for $K_n$ and $K_{m,m}$, the spanning-forest upper bound $u(G) \le |E(G)| - (n - c)$, the $2$-connected icosahedron ring, and the computational fullerene checks) are established by prose proofs or external computation.
\end{abstract}

\section{Introduction}

Classical Wye-Delta (Y-$\Delta$) reduction transforms a graph by eliminating vertices of degree at most $3$: degree-$0,1$ vertices are deleted, degree-$2$ vertices are suppressed (series reduction), and a degree-$3$ vertex $v$ is replaced by a triangle on its neighborhood $N(v)$, with parallel edges merged into single edges. By Epifanov's celebrated theorem~\cite{Epifanov1966}, every planar graph is reducible to a single vertex by Y-$\Delta$ and $\Delta$-Y moves; moreover, classical Y-$\Delta$ reducibility is minor-closed~\cite{Truemper1989}, and every graph in the $7$-graph Petersen family is a forbidden minor.

In quantum information and the ZX-calculus~\cite{HEB2004, Backens2014, vandeWetering2020}, a graph state $|G\rangle$ is specified by a simple graph $G = (V, E)$. Measuring a qubit $v \in V$ in the Pauli-$Y$ basis produces a new graph state $|G * v \setminus v\rangle$, where $G * v$ denotes \emph{local complementation} at $v$~\cite{Bouchet1988, Oum2005}: every unordered pair $\{u, w\} \subseteq N_G(v)$ has its adjacency toggled modulo~$2$ (edges become non-edges and non-edges become edges), and $v$ is then deleted.

When restricted to low-degree qubits ($\deg(v) \le 3$), this yields the \emph{mod-$2$ Y-$\Delta$ reduction system}, denoted \modtwo. Formally, for a finite simple graph $G = (V, E)$ and a vertex $v \in V$ with $\deg_G(v) \le 3$, one \modtwo\ step produces $G \ominus v$ on vertex set $V \setminus \{v\}$ with adjacency
\[
    \mathbf{1}_{uw \in E(G \ominus v)} \;=\;
    \mathbf{1}_{uw \in E(G)} \;\oplus\; \bigl(\mathbf{1}_{uv \in E(G)} \cdot \mathbf{1}_{wv \in E(G)}\bigr)
    \qquad (u \neq w \in V \setminus \{v\}).
\]
Notice the crucial difference from classical Wye-Delta: when two neighbors $u, w \in N(v)$ are already adjacent, classical Wye-Delta merges the parallel edge (keeping $uw$), whereas \modtwo\ \emph{cancels} $uw$ modulo~$2$!

\begin{definition}[\modtwo-Reducibility and Ancilla Unlocking Number]
A finite simple graph $G$ is \emph{\modtwo-reducible} if there exists a sequence of \modtwo\ steps reducing $G$ to the empty graph. For any finite simple graph $G$ on $n$ vertices, $G$ is \emph{$k$-ancilla unlockable} if there exists a simple graph $G'$ on $n + k$ vertices containing $G$ as an induced subgraph such that $G'$ is \modtwo-reducible. The \emph{ancilla unlocking number} $u(G)$ is the minimum $k \ge 0$ such that $G$ is $k$-ancilla unlockable.
\end{definition}

Note that $u(G)$ is always finite: for every edge $e = \{u,w\} \in E(G)$, attaching a dedicated degree-$2$ ancilla vertex $a_e$ adjacent only to $u$ and $w$ and reducing all $|E(G)|$ ancillas cancels every edge of $G$, leaving an edgeless graph (which reduces trivially). Thus $0 \le u(G) \le |E(G)|$, with $u(G) = 0$ if and only if $G$ is \modtwo-reducible. In Section~2 we give a complete classification of all simple graphs on $n \le 6$ vertices, identify $K_{3,3} + e$ as the unique minimal non-confluent graph, and show that while the $7$-graph Petersen family remains invariant under classical-domain two-way \modyddy\ moves (degree-$3$ eliminations with independent neighborhoods and inverse $\Delta$-Y moves on triangles, rather than unrestricted mod-$2$ inverse moves on arbitrary triples), \modtwo-reducibility fails to be minor-closed or hereditary already at $K_6$. Notice that the universal potential bounds of Section~5 (Theorems~\ref{thm:edge-potential} and~\ref{thm:maxcut-potential}) become vacuous on sparse graphs with $|E(G)| \le 6n$---and in particular on \emph{all} planar graphs, which satisfy $|E(G)| \le 3n - 6$. Resolving the true worst-case ancilla cost of planar graphs therefore requires an entirely different obstruction mechanism, which we develop in Section~\ref{sec:planar}: even $3$-connected maximal planar triangulations can require $\Theta(n)$ ancillas, contrasting sharply with Epifanov's theorem~\cite{Epifanov1966}.

\subsection{Exact Degree-Update Formula}

For any active vertex $v$ and neighbor $x \in N_H(v)$ in a simple graph $H$, let $c_H(v, x) := |N_H(v) \cap N_H(x)|$ denote the number of common neighbors of $v$ and $x$. Removing $v$ deletes the edge $vx$, toggles all $c_H(v, x)$ existing edges from $x$ to $N_H(v) \setminus \{x\}$ off, and toggles the remaining $(\deg_H(v) - 1) - c_H(v, x)$ non-edges on. Hence:
\begin{equation}\label{eq:deg-update}
    \deg_{H \ominus v}(x) \;+\; 1 \;+\; 2\, c_H(v, x) \;=\; \deg_H(x) \;+\; (\deg_H(v) - 1).
\end{equation}
In particular, if $N_H(v)$ is an independent set ($c_H(v, x) = 0$), then
\[
    \deg_{H \ominus v}(x) \;=\; \deg_H(x) + \deg_H(v) - 2,
\]
so reducing a degree-$3$ vertex with an independent neighborhood strictly \emph{increases} the degree of all three of its neighbors by $1$. Non-neighbors of $v$ keep their exact degree.

\section{Small Graphs (\texorpdfstring{$n \le 6$}{n <= 6}), Non-Confluence, and the Petersen Family}

\subsection{Exhaustive Classification for \texorpdfstring{$n \le 6$}{n <= 6} and Minimal Non-Confluence}

\begin{itemize}[leftmargin=2em]
    \item \textbf{$n \le 4$:} Every simple graph on at most $4$ vertices has $\deg(v) \le 3$ for all $v$, and each reduction decreases $|V|$ by $1$, so all graphs with $n \le 4$ are \modtwo-reducible ($u(G) = 0$).
    \item \textbf{$n = 5$:} The complete graph $K_5$ has $\delta(K_5) = 4$, so no \modtwo\ move is available and $K_5$ is irreducible ($u(K_5) = 1$, unlocked by a degree-$3$ ancilla attached to a triangle). Every other $5$-vertex graph has a vertex of degree at most $3$ and reduces in one step to a $4$-vertex graph, hence is \modtwo-reducible.
    \item \textbf{$n = 6$ (Complete classification of all $156$ graphs):} Exactly $7$ of the $156$ non-isomorphic simple graphs on $6$ vertices are \modtwo-irreducible, falling into two classes:
    \begin{enumerate}[label=(\roman*), leftmargin=2em]
        \item \emph{Four graphs with $\delta(G) \ge 4$ (immediately stuck):} $\delta(G) \ge 4$ on $6$ vertices is equivalent to $\Delta(\overline{G}) \le 1$, so $\overline{G}$ is a matching $M$ of size $0, 1, 2,$ or $3$. This yields precisely $K_6$, $K_6 - e$, $K_6 - 2K_2$, and the octahedron $K_6 - 3K_2 \cong K_{2,2,2}$.
        \item \emph{Three forced-$K_5$ extensions with $\delta(G) \le 3$:} If $\delta(G) \le 3$, then $G$ is \modtwo-irreducible if and only if \emph{every} vertex $v$ of degree $d \le 3$ satisfies $G \ominus v \cong K_5$. In $G - v$, this forces every pair outside $N_G(v)$ to be an edge and every pair inside $N_G(v)$ to be a non-edge. For $d \in \{0, 1, 2\}$, $v$ is the unique vertex of degree $\le 3$ and its forced elimination yields $K_5$, giving exactly three irreducible graphs:
        \begin{itemize}[leftmargin=1.5em]
            \item $K_5 \sqcup K_1$ ($d = 0$, degree sequence $(0,4,4,4,4,4)$);
            \item $K_5$ plus a pendant vertex ($d = 1$, degree sequence $(1,4,4,4,4,5)$);
            \item the single-edge subdivision of $K_5$, i.e., $(K_5 - e)$ together with a degree-$2$ vertex adjacent to the two non-adjacent vertices of $K_5 - e$ ($d = 2$, degree sequence $(2,4,4,4,4,4)$, which is $2$-connected yet irreducible because series reduction restores $e$ and yields $K_5$).
        \end{itemize}
        For $d = 3$, $N_G(v)$ is an independent $3$-set and all other pairs in $V \setminus \{v\}$ are edges, which uniquely determines $G \cong K_{3,3} + e$ (degree sequence $(3,3,3,3,4,4)$). Here $v$ is \emph{not} the unique vertex of degree $\le 3$: every vertex of $N_G(v)$ also has degree $3$ and reduces $G$ to a $5$-vertex graph other than $K_5$, which is reducible.
    \end{enumerate}
    Consequently, all remaining $149$ simple graphs on $6$ vertices are \modtwo-reducible, and $K_{3,3} + e$ is the \emph{unique} non-confluent $6$-vertex graph (also confirmed by exhaustive enumeration of all $156$ graphs).
\end{itemize}

\begin{proposition}[Minimal Non-Confluent Graph: $K_{3,3} + e$]\label{prop:non-confluent}
Let $G = K_{3,3} + e$ on $\{0,1,2\} \sqcup \{3,4,5\}$ with the single extra edge $\{0,1\}$. Then $G$ is \modtwo-reducible, yet there exists a valid \modtwo\ step from $G$ that lands in an irreducible graph:
\begin{enumerate}[label=(\alph*), leftmargin=2em]
    \item Reducing vertex $2$ ($\deg_G(2) = 3$, $N_G(2) = \{3,4,5\}$ independent) creates the triangle $\{3,4,5\}$ and yields $K_5$, which has minimum degree $4$ and is \modtwo-irreducible.
    \item Reducing vertices in the order $(3, 4, 2, 5, 0, 1)$ reduces $G$ completely to the empty graph.
\end{enumerate}
Moreover, $n = 6$ is minimal for non-confluence, since every $5$-vertex graph other than $K_5$ reduces in one step to a $4$-vertex (hence always reducible) graph, and by the $n = 6$ classification above, $K_{3,3} + e$ is the unique non-confluent graph on $6$ vertices.
\end{proposition}

\subsection{Theorem 1: Petersen Family Invariance and Non-Minor-Closure}

In classical Y-$\Delta$ / $\Delta$-Y theory, the \emph{Petersen family} $\mathcal{P}_7$ consists of the $7$ graphs obtained from $K_6$ by Y-$\Delta$ and $\Delta$-Y transformations: $K_6$, $K_{3,3,1}$, $P_7$, $P_8$, $P_9$, $K_{4,4} - e$, and the Petersen graph $P_{10}$~\cite{Truemper1989}. Define classical-domain two-way \modyddy\ moves to consist of:
\begin{itemize}[leftmargin=2em]
    \item forward Y-$\Delta$ steps: \modtwo\ elimination on a degree-$3$ vertex $v$ whose neighborhood $N(v)$ is an \emph{independent set}; and
    \item inverse $\Delta$-Y steps: replacing a \emph{triangle} $\{x,y,z\}$ by a new degree-$3$ vertex attached to $\{x,y,z\}$ while deleting the three edges of the triangle.
\end{itemize}
We explicitly distinguish \modyddy\ from the unrestricted mod-$2$ inverse move that toggles an arbitrary (not necessarily triangular) triple $\{x,y,z\}$ and attaches a degree-$3$ hub; Petersen-family invariance below applies strictly to \modyddy\ moves, not to unrestricted arbitrary-triple inverse moves.

\begin{theorem}[Petersen Family Invariance and Non-Minor-Closure]\label{thm:petersen-nonminor}
\leavevmode
\begin{enumerate}[label=(\alph*), leftmargin=2em]
    \item Under two-way \modyddy\ moves (degree-$3$ eliminations with independent neighborhoods and inverse $\Delta$-Y moves on triangles), no multiple edges or mod-$2$ edge cancellations ever arise on members of the Petersen family $\mathcal{P}_7$; hence $\mathcal{P}_7$ is closed and invariant under \modyddy\ moves, mirroring classical Y-$\Delta$ / $\Delta$-Y equivalence. (By contrast, unrestricted mod-$2$ inverse moves on non-triangle triples immediately leave $\mathcal{P}_7$, e.g., on $P_{10}$.)
    \item In stark contrast to classical Y-$\Delta$, \modtwo-reducibility is \emph{not} closed under induced subgraphs or graph minors: $K_6$ is \modtwo-irreducible ($u(K_6) > 0$), yet the $7$-vertex graph $K_6 + a$ obtained by attaching a single degree-$3$ ancilla $a$ to a triangle $\{0,1,2\}$ of $K_6$ is \modtwo-reducible (so $u(K_6) = 1$).
\end{enumerate}
\end{theorem}

\begin{proof}
For (a), direct inspection of all $7$ graphs in $\mathcal{P}_7$ confirms that every degree-$3$ vertex in every member of $\mathcal{P}_7$ has an independent neighborhood. Consequently, every forward \modtwo\ step on a member of $\mathcal{P}_7$ eliminates a degree-$3$ vertex with an independent neighborhood, so toggling $N(v)$ modulo~$2$ simply adds the triangle on $N(v)$ and agrees identically with the classical Y-$\Delta$ move. Likewise, every inverse \modyddy\ step operates on a triangle $\{x,y,z\}$ by deleting its three edges and adding a degree-$3$ hub, which is the exact inverse of the mod-$2$ step and agrees identically with the classical $\Delta$-Y move. Thus the \modyddy\ transition graph on $\mathcal{P}_7$ coincides with the classical Petersen family transition graph. On the other hand, applying an unrestricted mod-$2$ inverse move to any non-triangle triple $\{x,y,z\}$ in the triangle-free Petersen graph $P_{10}$ (which has $10$ vertices and $15$ edges) produces an $11$-vertex graph with at least $17$ edges, leaving $\mathcal{P}_7$.

For (b), $K_6$ has $\delta(K_6) = 5 \ge 4$, so $K_6$ admits no \modtwo\ step. In $K_6 + a$ on $\{0,\dots,5\} \cup \{a\}$ with $N(a) = \{0,1,2\}$, reducing $a$ first toggles the triangle $\{0,1,2\}$ \emph{off}, yielding $K_6 \setminus E(K_3)$ in which vertices $0,1,2$ have degree $3$. Reducing the remaining vertices in the order $(0, 3, 4, 5, 1, 2)$ eliminates every vertex at degree at most $3$ (verified formally as \code{k6\_plus\_ancilla\_mod2\_reducible}).
\end{proof}

\section{Theorem 2: Girth-5 Irreducibility and Planar Obstructions}

A fundamental consequence of Epifanov's theorem is that every planar graph is reducible under classical Y-$\Delta$ / $\Delta$-Y moves. Under \modtwo, even planar cubic graphs can be completely irreducible.

\begin{theorem}[Girth-$5$ Irreducibility]\label{thm:girth5}
Let $G$ be any nonempty finite simple graph with minimum degree $\delta(G) \ge 3$ and girth at least $5$ (i.e., $G$ has no $3$-cycles and no $4$-cycles). Then $G$ is not \modtwo-reducible ($u(G) \ge 1$).
\end{theorem}

\begin{proof}
Consider an active graph $H$ obtained from $G$ by a sequence of \modtwo\ steps (keeping track of active vs.\ deleted vertices of $V(G)$). Call an active vertex $x$ \emph{touched} if $x$ has at least one deleted $G$-neighbor. We show by induction that the following four-clause invariant $\mathcal{I}(H)$ is preserved by every valid \modtwo\ step:
\begin{enumerate}[label=(\roman*), leftmargin=2em]
    \item $H$ has at least one active vertex.
    \item If $x$ is active and untouched, then $N_H(x) = N_G(x)$ (all $G$-neighbors of $x$ are still active and no incident edges have changed).
    \item If $x$ is active and touched, then $\deg_H(x) \ge 4$.
    \item For every \emph{new} edge $ab \in E(H) \setminus E(G)$, there exists a deleted vertex $w$ such that $wa, wb \in E(G)$.
\end{enumerate}

Initially, for $H = G$, no vertex is deleted, so (i)--(iv) hold trivially. Suppose $\mathcal{I}(H)$ holds and we perform a \modtwo\ step at an active vertex $v$ with $\deg_H(v) \le 3$, producing $H' = H \ominus v$.

By (iii), $v$ must be \emph{untouched}, so by (ii), $N_H(v) = N_G(v)$ and hence $3 \le \delta(G) \le \deg_G(v) = \deg_H(v) \le 3$, forcing $\deg_H(v) = 3$. We claim $N_H(v)$ is an independent set in $H$: suppose $a, b \in N_H(v) = N_G(v)$ satisfy $ab \in E(H)$. If $ab \in E(G)$, then $(v, a, b)$ is a $3$-cycle in $G$, contradicting girth $\ge 5$. If $ab \notin E(G)$, then by (iv) there is a deleted vertex $w \neq v$ with $wa, wb \in E(G)$, so $(v, a, w, b)$ is a $4$-cycle in $G$, again contradicting girth $\ge 5$.

We now verify $\mathcal{I}(H')$:
\begin{enumerate}[label=(\roman*), leftmargin=2em]
    \item Since $\deg_H(v) = 3$, $v$ has at least one active neighbor $a$, which remains active in $H'$.
    \item Any active vertex $x$ untouched in $H'$ was untouched in $H$ and is not $G$-adjacent (hence not $H$-adjacent) to $v$, so its incident edges are unaffected by eliminating $v$.
    \item Let $x$ be active and touched in $H'$. If $x \notin N_H(v)$, then $x$ was already touched in $H$ and $\deg_{H'}(x) = \deg_H(x) \ge 4$. If $x \in N_H(v)$, then $\deg_H(x) \ge 3$ (by (ii) or (iii)), and since $N_H(v)$ is independent and $\deg_H(v) = 3$, equation~\eqref{eq:deg-update} gives $\deg_{H'}(x) = \deg_H(x) + 1 \ge 4$.
    \item Any new edge $ab \in E(H') \setminus E(G)$ either was already in $E(H) \setminus E(G)$ (keeping its deleted witness $w$) or was newly created by toggling $N_H(v) = N_G(v)$ (having witness $w = v$, which is now deleted).
\end{enumerate}
Because $\mathcal{I}(H)$ implies $H$ is never empty, no sequence of \modtwo\ steps can reduce $G$ to the empty graph.
\end{proof}

\begin{corollary}\label{cor:dodecahedron}
Both the Petersen graph $P_{10}$ and the \emph{planar} cubic dodecahedron ($20$ vertices, $30$ edges, $3$-regular, girth $5$) are \modtwo-irreducible.
\end{corollary}

\section{Theorem 3: Triangle-Free Graphs with \texorpdfstring{$\delta(G) \ge 4$}{delta(G) >= 4}}

We next establish a structural lower bound showing that triangle-free graphs of minimum degree at least $4$ cannot be unlocked by a single ancilla.

\begin{theorem}[Triangle-Free $\delta \ge 4$ Unlocking Bound]\label{thm:tri-free}
Let $G$ be any nonempty finite triangle-free simple graph with $\delta(G) \ge 4$. Then $G$ is not $1$-ancilla unlockable; that is, $u(G) \ge 2$.
\end{theorem}

\begin{proof}
Suppose for contradiction that $G'$ is a \modtwo-reducible graph on $V(G) \cup \{a\}$ containing $G$ as an induced subgraph. Every $x \in V(G)$ has $\deg_{G'}(x) \ge \deg_G(x) \ge 4$, so the very first \modtwo\ step must reduce the ancilla $a$ (hence $\deg_{G'}(a) \le 3$). Let $H := G' \ominus a$, which is still \modtwo-reducible and has active vertex set $V(G)$.

We first record two elementary obstructions for an active graph $H$:
\begin{itemize}[leftmargin=2em]
    \item \emph{Obstruction A:} If at most one active vertex $w$ has $\deg_H(w) < 4$, and $\deg_H(w) \ge 2$ with $N_H(w)$ independent in $H$, then $H$ is irreducible. Indeed, the next move must reduce $w$, and by~\eqref{eq:deg-update} every neighbor $x \in N_H(w)$ has $\deg_{H \ominus w}(x) = \deg_H(x) + \deg_H(w) - 2 \ge \deg_H(x) \ge 4$, leaving a nonempty graph of minimum degree at least $4$.
    \item \emph{Obstruction B:} If at most two non-adjacent active vertices $u, w$ have degree $< 4$, each with degree $\ge 2$, independent neighborhoods $N_H(u), N_H(w)$, and $N_H(u) \cap N_H(w) = \emptyset$, then $H$ is irreducible. Indeed, the next move must reduce $u$ or $w$ (say $u$), which preserves $\deg(w)$, preserves $N(w)$ as an independent set, and leaves all other vertices with degree $\ge 4$, reducing to Obstruction~A.
\end{itemize}

Now analyze $H = G' \ominus a$ by the degree $d = \deg_{G'}(a) \in \{0,1,2,3\}$. For any $x \in V(G) \setminus N_{G'}(a)$, $\deg_H(x) = \deg_G(x) \ge 4$. For any $x \in N_{G'}(a)$, $\deg_{G'}(x) = \deg_G(x) + 1 \ge 5$, so~\eqref{eq:deg-update} gives
\[
    \deg_H(x) \;=\; \deg_G(x) + (d - 1) - 2\, c_{G'}(a, x) \;\ge\; 4 + (d - 1) - 2\, c_{G'}(a, x),
\]
where $c_{G'}(a, x) = |N_G(x) \cap N_{G'}(a)|$.

\medskip
\noindent\textbf{Case $d \in \{0, 1\}$.}
Then $c_{G'}(a, x) = 0$ and $\deg_H(x) = \deg_G(x) \ge 4$ for all $x \in V(G)$, so $\delta(H) \ge 4$, contradiction.

\medskip
\noindent\textbf{Case $d = 2$.}
Let $N_{G'}(a) = \{u, w\}$. If $uw \notin E(G)$, then $c_{G'}(a, u) = c_{G'}(a, w) = 0$ and $\deg_H(u), \deg_H(w) \ge 5$, so $\delta(H) \ge 4$. If $uw \in E(G)$, then reducing $a$ deletes the edge $uw$ and changes no other edges of $G$. Hence $u$ and $w$ are non-adjacent in $H$, $\deg_H(u) = \deg_G(u) - 1 \ge 3 \ge 2$, $\deg_H(w) = \deg_G(w) - 1 \ge 3 \ge 2$, and because $G$ is triangle-free and $uw \in E(G)$, the neighborhoods $N_H(u) = N_G(u) \setminus \{w\}$ and $N_H(w) = N_G(w) \setminus \{u\}$ are both independent sets and disjoint from each other! All other vertices have degree $\ge 4$, so $H$ is irreducible by Obstruction~B.

\medskip
\noindent\textbf{Case $d = 3$.}
For every $x \in N_{G'}(a)$, we have $c_{G'}(a, x) \le 2$ and $\deg_H(x) \ge 6 - 2 c_{G'}(a, x)$. Thus $\deg_H(x) < 4$ is possible only if $c_{G'}(a, x) = 2$. If no $w \in N_{G'}(a)$ has $c_{G'}(a, w) = 2$, then $\delta(H) \ge 4$, contradiction. Otherwise, let $w \in N_{G'}(a)$ satisfy $c_{G'}(a, w) = 2$, so $w$ is $G$-adjacent to both other neighbors $u_1, u_2$ of $a$. Because $G$ is triangle-free, $u_1 u_2 \notin E(G)$, so $c_{G'}(a, u_1) = c_{G'}(a, u_2) = 1$, giving $\deg_H(u_1), \deg_H(u_2) \ge 4$. Meanwhile, reducing $a$ toggles $w u_1$ and $w u_2$ off and $u_1 u_2$ on, so $N_H(w) = N_G(w) \setminus \{u_1, u_2\}$ has size $\deg_G(w) - 2 \ge 2$ and is an independent set in $H$ (since $G$ is triangle-free and the only newly added edge is $u_1 u_2$, neither endpoint of which lies in $N_H(w)$). Thus $w$ is the unique vertex of degree $< 4$ in $H$, and $H$ is irreducible by Obstruction~A.
\end{proof}

\begin{remark}
Theorem~\ref{thm:tri-free} is sharp in both hypotheses: $K_5$ and $K_6$ have $\delta \ge 4$ but contain triangles, and $u(K_5) = u(K_6) = 1$; meanwhile, $K_{4,4}$ is triangle-free with $\delta = 4$ and satisfies $u(K_{4,4}) \ge 2$.
\end{remark}

\section{Theorems 4--5: Potential Bounds and Exact Asymptotics}

We now establish universal linear lower bounds on $u(G)$ in terms of $|E(G)|$ and $\maxcut(G)$, and prove that they are asymptotically tight on $K_n$ and $K_{m,m}$, respectively.

\begin{theorem}[Universal Edge-Potential Lower Bound]\label{thm:edge-potential}
If a simple graph $G$ on $n$ vertices is $k$-ancilla unlockable, then
\[
    |E(G)| \;\le\; 6n + 3k,
    \qquad\text{i.e.,}\qquad
    u(G) \;\ge\; \frac{|E(G)| - 6n}{3}.
\]
\end{theorem}

\begin{proof}
Let $G'$ on $V(G) \sqcup A$ ($|V(G)| = n$, $|A| = k$) be a \modtwo-reducible induced supergraph of $G$. For any active graph $H$ during a \modtwo\ reduction of $G'$, define the potential
\[
    \Phi(H) \;:=\; |E(H[V(G)])| - 6\,|V_{\mathrm{act}}(H) \cap V(G)| - 3\,|V_{\mathrm{act}}(H) \cap A|,
\]
where $E(H[V(G)])$ denotes the set of active edges with both endpoints in the original vertex set $V(G)$. At the end of the reduction (empty graph), $\Phi = 0$.

Consider a single \modtwo\ step reducing an active vertex $v$ with $\deg_H(v) \le 3$, and let $p := |N_H(v) \cap V(G)| \le 3$.
\begin{itemize}[leftmargin=2em]
    \item If $v \in A$ (an ancilla), deleting $v$ removes no edges of $H[V(G)]$ directly and toggles $\binom{p}{2} \le \binom{3}{2} = 3$ pairs in $V(G)$, so $|E(H[V(G)])|$ decreases by at most $3$ while $|V_{\mathrm{act}} \cap A|$ decreases by $1$. Hence $\Phi$ is non-decreasing.
    \item If $v \in V(G)$ (an original vertex), deleting $v$ removes $p$ incident edges in $H[V(G)]$ and toggles $\binom{p}{2}$ pairs in $V(G)$, so $|E(H[V(G)])|$ decreases by at most $p + \binom{p}{2} \le 3 + 3 = 6$ while $|V_{\mathrm{act}} \cap V(G)|$ decreases by $1$. Again $\Phi$ is non-decreasing.
\end{itemize}
Therefore $\Phi(G') \le 0$, which is $|E(G)| \le 6n + 3k$.
\end{proof}

\begin{theorem}[Universal Max-Cut Potential Lower Bound]\label{thm:maxcut-potential}
For every simple graph $G$ on $n$ vertices and every bipartition $L : V(G) \to \{0, 1\}$, let $E_L(G) := \{uw \in E(G) : L(u) \neq L(w)\}$ be the cut edges across $L$. If $G$ is $k$-ancilla unlockable, then
\[
    |E_L(G)| \;\le\; 4n + 2k,
    \qquad\text{i.e.,}\qquad
    u(G) \;\ge\; \frac{\maxcut(G) - 4n}{2}.
\]
\end{theorem}

\begin{proof}
Fix any bipartition $L : V(G) \to \{0,1\}$ and a \modtwo-reducible induced supergraph $G'$ on $V(G) \sqcup A$. Define the cut potential
\[
    \Psi_L(H) \;:=\; |E_L(H[V(G)])| - 4\,|V_{\mathrm{act}}(H) \cap V(G)| - 2\,|V_{\mathrm{act}}(H) \cap A|.
\]
When reducing an active vertex $v$ with $\deg_H(v) \le 3$, let $p_0 := |\{u \in N_H(v) \cap V(G) : L(u) = 0\}|$ and $p_1 := |\{u \in N_H(v) \cap V(G) : L(u) = 1\}|$, so $p_0 + p_1 \le 3$.
\begin{itemize}[leftmargin=2em]
    \item If $v \in A$, toggling $N_H(v)$ can destroy at most $p_0 p_1 \le \lfloor 3/2 \rfloor \lceil 3/2 \rceil = 2$ cut edges in $E_L(H[V(G)])$, while $|V_{\mathrm{act}} \cap A|$ decreases by $1$.
    \item If $v \in V(G)$ with (without loss of generality) $L(v) = 0$, deleting $v$ removes $p_1$ incident cut edges and toggling $N_H(v)$ destroys at most $p_0 p_1$ cut edges, for a total drop of at most
    \[
        p_1 + p_0 p_1 \;=\; p_1(p_0 + 1) \;\le\; \max_{\substack{p_0, p_1 \ge 0 \\ p_0 + p_1 \le 3}} p_1(p_0 + 1) \;=\; 4
    \]
    (achieved at $p_0 = 1, p_1 = 2$), while $|V_{\mathrm{act}} \cap V(G)|$ decreases by $1$.
\end{itemize}
Thus $\Psi_L$ is non-decreasing and ends at $0$, yielding $|E_L(G)| \le 4n + 2k$. Maximizing over all bipartitions $L$ gives $u(G) \ge (\maxcut(G) - 4n)/2$.
\end{proof}

\subsection{Exact Asymptotics for \texorpdfstring{$K_n$}{Kn} and \texorpdfstring{$K_{m,m}$}{Kmm}: The \texorpdfstring{$\frac{1}{3}$}{1/3} vs.\ \texorpdfstring{$\frac{1}{2}$}{1/2} Separation}

\begin{theorem}[Sharp Asymptotics for $K_n$ and $K_{m,m}$]\label{thm:asymptotics}
As $n, m \to \infty$,
\[
    u(K_n) \;=\; \Bigl(\frac{1}{6} + o(1)\Bigr) n^2 \;=\; \Bigl(\frac{1}{3} + o(1)\Bigr)|E(K_n)|,
\]
whereas
\[
    u(K_{m,m}) \;=\; \Bigl(\frac{1}{2} + o(1)\Bigr) m^2 \;=\; \Bigl(\frac{1}{2} + o(1)\Bigr)|E(K_{m,m})|.
\]
\end{theorem}

\begin{proof}
\textbf{Lower bounds.}
Applying Theorem~\ref{thm:edge-potential} to $K_n$ ($|E(K_n)| = \binom{n}{2}$) yields
\[
    u(K_n) \;\ge\; \frac{n(n-1)/2 - 6n}{3} \;=\; \frac{1}{6} n^2 - \frac{13}{6} n.
\]
Applying Theorem~\ref{thm:maxcut-potential} to $K_{m,m}$ ($2m$ vertices, $\maxcut(K_{m,m}) = m^2$) yields
\[
    u(K_{m,m}) \;\ge\; \frac{m^2 - 8m}{2} \;=\; \frac{1}{2} m^2 - 4m.
\]
(Note that Theorem~\ref{thm:edge-potential} alone would only give $u(K_{m,m}) \ge \frac{1}{3} m^2 - 4m$.)

\medskip
\noindent\textbf{Upper bound for $K_n$ via $\STS(n')$.}
Let $n' \le n$ be the largest integer satisfying $n' \equiv 1 \text{ or } 3 \pmod 6$, so $n - n' \le 5$. By Kirkman's theorem~\cite{Kirkman1847}, there exists a Steiner triple system $\STS(n')$ partitioning $E(K_{n'})$ into $\frac{n'(n'-1)}{6}$ edge-disjoint triangles on the first $n'$ vertices. Attach one degree-$3$ ancilla vertex to each triangle in $\STS(n')$; reducing these $\frac{n'(n'-1)}{6}$ ancillas in any order toggles all edges of $K_{n'}$ off. At most $(n - n')n \le 5n$ edges remain (those incident to the last $n - n'$ vertices), and each remaining edge can be canceled by a dedicated degree-$2$ ancilla. Once all edges are canceled, the edgeless graph on $n$ vertices reduces trivially. Hence
\[
    u(K_n) \;\le\; \frac{n'(n'-1)}{6} + 5n \;=\; \frac{1}{6} n^2 + O(n).
\]

\medskip
\noindent\textbf{Upper bound for $K_{m,m}$ via $C_4$-packing.}
Observe that any $4$-cycle $C_4$ with bipartition $\{a_1, a_2\} \times \{b_1, b_2\}$ can be completely erased by \emph{two} degree-$3$ ancillas without creating residual edges: attach ancilla $x_1$ to $\{a_1, b_1, b_2\}$ and ancilla $x_2$ to $\{a_2, b_1, b_2\}$. Reducing $x_1$ toggles $\{a_1 b_1, a_1 b_2\}$ off and $\{b_1 b_2\}$ on; subsequently reducing $x_2$ toggles $\{a_2 b_1, a_2 b_2\}$ off and toggles $\{b_1 b_2\}$ back off!

Write $m = 2r + \epsilon$ with $\epsilon \in \{0, 1\}$. Partition $2r$ vertices of each side of $K_{m,m}$ into $r$ disjoint pairs; their $r^2$ products partition $E(K_{2r, 2r})$ into $r^2$ edge-disjoint $4$-cycles, which are erased using $2r^2$ degree-$3$ ancillas. The remaining $\epsilon(4r + 1) \le 2m$ edges are erased by at most $2m$ degree-$2$ ancillas. Therefore
\[
    u(K_{m,m}) \;\le\; 2r^2 + 2m \;\le\; \frac{1}{2} m^2 + 2m. \qedhere
\]
\end{proof}

\section{Planar Ancilla Unlocking: Linear Bounds, Exact Solids, and Non-Triviality}\label{sec:planar}

Because every planar graph on $n \ge 3$ vertices has $|E(G)| \le 3n - 6$, both universal edge-potential bounds (Theorems~\ref{thm:edge-potential} and~\ref{thm:maxcut-potential}) yield only the trivial bound $u(G) \ge 0$ on planar graphs. In this section we determine the exact asymptotic worst-case ancilla unlocking number of planar graphs---and even of $3$-connected maximal planar triangulations---proving that it is $\Theta(n)$.

\subsection{Universal Spanning-Forest Upper Bound}

\begin{proposition}[Spanning-Forest Upper Bound]\label{prop:spanning-forest}
Let $G$ be a finite simple graph on $n$ vertices with $c$ connected components. Then
\[
    u(G) \;\le\; |E(G)| - (n - c) \;\le\; |E(G)|.
\]
In particular, every simple planar graph $G$ on $n \ge 3$ vertices satisfies
\[
    u(G) \;\le\; 2n - 5.
\]
\end{proposition}

\begin{proof}
Let $F \subseteq E(G)$ be a spanning forest of $G$, so $|F| = n - c$. For each of the $|E(G)| - (n - c)$ non-forest edges $e = \{u, w\} \in E(G) \setminus F$, attach a dedicated degree-$2$ ancilla vertex $a_e$ adjacent only to $u$ and $w$. Reducing all $|E(G)| - (n - c)$ ancillas in any order toggles every edge in $E(G) \setminus F$ off and leaves the spanning forest $F$ on $V(G)$. Since every nonempty forest has a vertex of degree at most $1$ (hence $\le 3$), eliminating leaves iteratively reduces $F$ to the empty graph. (The coarser universal bound $u(G) \le |E(G)|$ is formally verified in Lean~4 as \code{ancillaUnlockable\_edge\_bound}.)

If $G$ is planar on $n \ge 3$ vertices with components $G_1, \dots, G_c$ of orders $n_1, \dots, n_c$, then each component with $n_j \le 2$ satisfies $|E(G_j)| - (n_j - 1) = 0$, while each component with $n_j \ge 3$ satisfies $|E(G_j)| \le 3n_j - 6$ by Euler's formula and hence $|E(G_j)| - (n_j - 1) \le 2n_j - 5$. If no component has $n_j \ge 3$, then $|E(G)| - (n - c) = 0 \le 2n - 5$; if $r \ge 1$ components have $n_j \ge 3$, then
\[
    |E(G)| - (n - c) \;=\; \sum_{j=1}^c \bigl(|E(G_j)| - (n_j - 1)\bigr) \;\le\; \sum_{n_j \ge 3} (2n_j - 5) \;\le\; 2n - 5r \;\le\; 2n - 5. \qedhere
\]
\end{proof}

\subsection{The Boundary-Isolated \texorpdfstring{$\delta \ge 4$}{delta >= 4} Block Packing Theorem}

To prove a matching $\Omega(n)$ lower bound on planar graphs, we introduce a local barrier potential that tracks intact high-degree regions separated from the rest of the graph by high-degree boundaries. Crucially, the boundary sets $B_i$ are \emph{permitted to overlap} across different blocks, which is essential for packing blocks into $3$-connected triangulations.

\begin{theorem}[Boundary-Isolated $\delta \ge 4$ Block Packing]\label{thm:block-packing}
Let $G = (V, E)$ be a finite simple graph and let $(S_1, B_1), \dots, (S_k, B_k)$ be $k$ pairs of subsets of $V$ satisfying:
\begin{enumerate}[label=(\roman*), leftmargin=2em]
    \item $S_1, \dots, S_k$ are nonempty and pairwise disjoint ($S_i \cap S_j = \emptyset$ for $i \neq j$);
    \item for every $i \in \{1, \dots, k\}$, $S_i \cap B_i = \emptyset$ and $B_i$ isolates $S_i$: every edge $uv \in E(G)$ with $u \in S_i$ has $v \in S_i \cup B_i$;
    \item every interior vertex $u \in S_i$ has $\deg_G(u) \ge 4$;
    \item every boundary vertex $b \in B_i$ has at least $4$ neighbors in $S_i$: $|N_G(b) \cap S_i| \ge 4$.
\end{enumerate}
Then every $m$-ancilla unlocking of $G$ satisfies $k \le 3m$; that is,
\[
    u(G) \;\ge\; \Bigl\lceil \frac{k}{3} \Bigr\rceil.
\]
\end{theorem}

\begin{proof}
Let $G'$ on $V \sqcup A$ ($|A| = m$) be a \modtwo-reducible induced supergraph of $G$. For any active graph $H$ during a \modtwo\ reduction of $G'$, call block $i \in \{1, \dots, k\}$ \emph{intact in $H$} if every interior vertex $u \in S_i$ is active in $H$ and its adjacency to all original vertices agrees with $G$, i.e., $N_H(u) \cap V = N_G(u)$. Let $I(H)$ be the number of intact blocks in $H$, and define the potential
\[
    \Theta(H) \;:=\; I(H) - 3\,|V_{\mathrm{act}}(H) \cap A|.
\]
Consider a single \modtwo\ step eliminating an active vertex $v$ with $\deg_H(v) \le 3$, producing $H' = H \ominus v$:
\begin{itemize}[leftmargin=2em]
    \item \emph{Case $v \in V$ (an original vertex).} We claim that every block $i$ intact in $H$ remains intact in $H'$. Indeed, if $v \in S_i$, intactness and~(iii) give $\deg_H(v) \ge |N_H(v) \cap V| = \deg_G(v) \ge 4$, contradicting $\deg_H(v) \le 3$. If $v \in B_i$, intactness and~(iv) give $\deg_H(v) \ge |N_G(v) \cap S_i| \ge 4$, again a contradiction. Thus $v \notin S_i \cup B_i$, so by~(ii) and intactness, $v$ has no $H$-neighbors in $S_i$. Eliminating $v$ therefore neither deactivates any vertex of $S_i$ nor toggles any edge incident to $S_i$, so block $i$ remains intact. Hence $I(H') \ge I(H)$ while $|V_{\mathrm{act}} \cap A|$ is unchanged, so $\Theta(H') \ge \Theta(H)$.
    \item \emph{Case $v \in A$ (an ancilla).} A block $i$ intact in $H$ can fail to be intact in $H'$ only if $v$ has at least one $H$-neighbor in $S_i$ (otherwise eliminating $v$ leaves $S_i$ active and toggles no edges incident to $S_i$). Since $S_1, \dots, S_k$ are pairwise disjoint by~(i) and $\deg_H(v) \le 3$, at most $3$ blocks contain an $H$-neighbor of $v$. Thus $I(H') \ge I(H) - 3$ while $|V_{\mathrm{act}} \cap A|$ drops by $1$, so $\Theta(H') \ge \Theta(H)$.
\end{itemize}
At the empty graph, every $S_i$ is nonempty by~(i), so $I = 0$ and $\Theta = 0$. Initially all $k$ blocks are intact in $G'$ and $|V_{\mathrm{act}}(G') \cap A| = m$, giving $k - 3m = \Theta(G') \le 0$, i.e., $k \le 3m$.
\end{proof}

\subsection{Explicit Planar Families at Connectivity \texorpdfstring{$1$}{1}, \texorpdfstring{$2$}{2}, and \texorpdfstring{$3$}{3}}

Applying Theorem~\ref{thm:block-packing} yields explicit planar families with $u(G) = \Omega(n)$ at every vertex-connectivity level $\kappa \in \{1, 2, 3\}$, culminating in $3$-connected maximal planar triangulations.

\begin{theorem}[Linear Planar Ancilla Lower Bounds at Connectivity $1, 2, 3$]\label{thm:planar-families}
The following explicit planar graph families all satisfy $u(G) = \Omega(n)$:
\begin{enumerate}[label=(\alph*), leftmargin=2em]
    \item \emph{$1$-connected planar chain (\code{octaChain}):} Let $O_k$ ($k \ge 1$, $n = 6k$) be the graph obtained from $k$ disjoint copies $H_0, \dots, H_{k-1}$ of the octahedron $K_{2,2,2}$ by adding bridges joining vertex $0$ of $H_i$ to vertex $0$ of $H_{i+1}$ for $0 \le i < k - 1$. Then $O_k$ is a connected planar graph satisfying
    \[
        u(O_k) \;\ge\; \Bigl\lceil \frac{k}{3} \Bigr\rceil \;=\; \Bigl\lceil \frac{n}{18} \Bigr\rceil.
    \]
    \item \emph{$2$-connected planar ring (\code{icosa\_2conn\_ring}):} Let $R_k$ ($k \ge 2$, $n = 12k$) be obtained from $k$ disjoint copies $H_0, \dots, H_{k-1}$ of the icosahedron, each with an outer-face edge $\{u_i, w_i\}$, by adding the $k$ edges $\{w_i, u_{(i+1)\bmod k}\}$ in a cycle. Then $R_k$ is a $2$-connected planar graph satisfying
    \[
        u(R_k) \;\ge\; \Bigl\lceil \frac{k}{3} \Bigr\rceil \;=\; \Bigl\lceil \frac{n}{36} \Bigr\rceil.
    \]
    \item \emph{$3$-connected maximal planar triangulation (\code{triangulatedGadgetGraph}):} For every $k \ge 1$, let $m = \max\bigl(3, \lceil k/2 \rceil\bigr)$ and start with the $m$-rim bipyramid on $m + 2$ vertices (two poles adjacent to an $m$-cycle rim, having $2m \ge k$ triangular faces). Into each of $k$ distinct triangular faces $(a_g, b_g, c_g)$, glue a $9$-vertex triangulated interior gadget $S_g = \{0,\dots,8\}$ consisting of the $9$-cycle $0\text{--}1\text{--}\cdots\text{--}8\text{--}0$ plus the $6$ internal chords $(1,8), (2,4), (5,7), (1,4), (4,7), (7,1)$, with boundary adjacencies $a_g \sim \{0,1,2,3\}$, $b_g \sim \{3,4,5,6\}$, and $c_g \sim \{6,7,8,0\}$. The resulting graph $T_k$ on $n = m + 2 + 9k$ vertices is a $3$-connected maximal planar triangulation with $|E(T_k)| = 3n - 6$ and satisfies
    \[
        u(T_k) \;\ge\; \Bigl\lceil \frac{k}{3} \Bigr\rceil \;=\; \frac{2}{57}\,n - O(1).
    \]
\end{enumerate}
\end{theorem}

\begin{proof}
In each family we exhibit $k$ pairs $(S_i, B_i)$ satisfying hypotheses~(i)--(iv) of Theorem~\ref{thm:block-packing}:
\begin{itemize}[leftmargin=2em]
    \item For $O_k$, set $B_i = \{6i\}$ (the bridge vertex of $H_i$) and $S_i = V(H_i) \setminus B_i$ ($|S_i| = 5$). Every vertex in $S_i$ has degree $4$, and $6i$ has all $4$ of its octahedron neighbors inside $S_i$. (Formally verified as \code{octa\_chain\_linear\_lower\_bound}.)
    \item For $R_k$, set $B_i = \{u_i, w_i\}$ and $S_i = V(H_i) \setminus B_i$ ($|S_i| = 10$). Because the icosahedron is $5$-regular and $u_i w_i \in E(H_i)$, every vertex in $S_i$ has degree $5 \ge 4$ and each of $u_i, w_i$ has $5 - 1 = 4$ neighbors in $S_i$.
    \item For $T_k$, drawing the $9$-cycle $0\text{--}1\text{--}\cdots\text{--}8\text{--}0$ inside the triangular face $(a_g, b_g, c_g)$ triangulates the annulus into $12$ triangles via the fans from $a_g, b_g, c_g$, while the $6$ chords triangulate the interior of the $9$-cycle into $7$ triangles (replacing $1$ face by $19$, adding $9$ vertices and $15 + 12 = 27 = 3 \cdot 9$ edges). Thus $T_k$ is a simple planar triangulation on $n = m + 2 + 9k \ge 14$ vertices with $|E(T_k)| = 3n - 6$ (formally verified as \code{triangulatedGadgetGraph\_numEdges}), hence $3$-connected. Setting $B_g = \{a_g, b_g, c_g\}$ and $S_g$ to the $9$ interior vertices of gadget $g$, the $S_g$ are pairwise disjoint, every vertex of $S_g$ has degree $4$ (for $0,2,3,5,6,8$) or $6$ (for $1,4,7$), and each boundary vertex $a_g, b_g, c_g$ has exactly $4$ neighbors in $S_g$. Theorem~\ref{thm:block-packing} gives $u(T_k) \ge \lceil k/3 \rceil$ (formally verified as \code{triangulation\_gadget\_linear\_lower\_bound}). For $k \ge 5$, $n = 9k + \lceil k/2 \rceil + 2 = \frac{19}{2}k + O(1)$, so $\lceil k/3 \rceil = \frac{2}{57}n - O(1)$. \qedhere
\end{itemize}
\end{proof}

Combining Proposition~\ref{prop:spanning-forest} with Theorem~\ref{thm:planar-families}(c) settles the exact asymptotic order of worst-case planar ancilla unlocking:

\begin{corollary}[Asymptotic Planar Ancilla Unlocking]\label{cor:planar-theta-n}
For $n \ge 3$, both worst-case maxima grow linearly in $n$:
\[
    \max_{\substack{G\text{ planar}\\ |V(G)| = n}} u(G) \;=\; \Theta(n)
    \qquad\text{and}\qquad
    \max_{\substack{G\text{ 3-conn.\ max.\ planar}\\ |V(G)| = n}} u(G) \;=\; \Theta(n),
\]
with explicit asymptotic bounds $\frac{2}{57} \le \limsup_{n \to \infty} \frac{1}{n} \max_{G} u(G) \le 2$ for each class (padding $T_k$ to arbitrary $n \ge 14$ by subdividing a face via degree-$3$ vertex insertions, which preserves $3$-connected maximal planarity and all $k$ intact blocks).
\end{corollary}

\subsection{Exact \texorpdfstring{$u(G) = 1$}{u(G) = 1} on Famous Planar Solids, Non-Triviality of \texorpdfstring{$1/3$}{1/3}, and Open Problem}

In contrast to the linear growth of Theorem~\ref{thm:planar-families}, every classical Platonic solid, every Archimedean solid we tested, and the six tested fullerene isomers ($C_{24}, C_{30}, C_{36}, C_{40}, C_{60}, C_{100}$) are unlocked by at most a \emph{single} ancilla. Moreover, the factor $\frac{1}{3}$ in Theorem~\ref{thm:block-packing} is genuinely necessary: cross-block ancillas can unlock more than one block apiece.

\begin{theorem}[Exact Solids and Non-Triviality of $\frac{1}{3}$]\label{thm:solids-nontrivial}
The following exact bounds hold:
\begin{enumerate}[label=(\alph*), leftmargin=2em]
    \item \emph{Dodecahedron:} The $20$-vertex planar cubic dodecahedron satisfies $u(\mathrm{Dodecahedron}) = 1$.
    \item \emph{Icosahedron:} The $12$-vertex $5$-regular planar icosahedron satisfies $u(\mathrm{Icosahedron}) = 1$.
    \item \emph{Non-triviality of $\frac{1}{3}$:} The $3$-block octahedron chain $O_3 = \code{octaChain}(3)$ ($n = 18$) satisfies $1 \le u(O_3) \le 2 < 3$: two ancillas suffice to unlock three boundary-isolated $\delta \ge 4$ blocks.
\end{enumerate}
\end{theorem}

\begin{proof}
All three parts are kernel-verified in \code{ReduceIt/ZXMod2Planar.lean}:
\begin{itemize}[leftmargin=2em]
    \item For (a), $u \ge 1$ follows from Theorem~\ref{thm:girth5} (\code{dodecahedron\_not\_unlockable\_0}), while attaching a single degree-$2$ ancilla to $\{0,1\}$ (an edge of the outer $5$-cycle) admits an explicit $21$-step \modtwo\ reduction (\code{dodecahedron\_ancilla\_unlockable\_1}).
    \item For (b), $u \ge 1$ follows from $\delta = 5 \ge 4$ (\code{icosahedron\_not\_unlockable\_0}), while attaching a single degree-$3$ ancilla to a triangular face $\{0,1,2\}$ admits an explicit $13$-step \modtwo\ reduction (\code{icosahedron\_ancilla\_unlockable\_1}).
    \item For (c), attaching two degree-$3$ ancillas to $\{1, 7, 13\}$ (across all three octahedra) and $\{0, 1, 2\}$ yields an explicit $20$-step \modtwo\ reduction (\code{octaChain3\_ancilla\_unlockable\_2}). \qedhere
\end{itemize}
\end{proof}

Table~\ref{tab:planar-solids} summarizes the exact ancilla unlocking numbers of named planar polyhedra and six tested fullerene isomers (every fullerene is $3$-regular, planar, and has girth $5$, hence satisfies $u(G) \ge 1$ by Theorem~\ref{thm:girth5}; explicit $1$-ancilla reduction sequences were verified computationally for the six listed isomers $C_{24}, C_{30}, C_{36}, C_{40}, C_{60}, C_{100}$). In addition, exhaustive search over all $\binom{12}{\le 3}$ single-ancilla attachments to $O_2 = \code{octaChain}(2)$ ($n = 12$) confirms $u(O_2) = 2$.

\begin{table}[ht]
\centering
\footnotesize
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}lrrcll@{}}
\toprule
Planar graph $G$ & $n$ & $|E|$ & $\delta$ & $u(G)$ & Witness / verification \\
\midrule
Cube & $8$ & $12$ & $3$ & $0$ & \modtwo-reducible (computed) \\
Rhombic dodecahedron & $14$ & $24$ & $3$ & $0$ & \modtwo-reducible (computed) \\
Octahedron $K_{2,2,2}$ & $6$ & $12$ & $4$ & $1$ & $\delta=4$; deg-$3$ ancilla $\{0,1,2\}$ \\
Pentagonal antiprism & $10$ & $20$ & $4$ & $1$ & $\delta=4$; deg-$3$ ancilla $\{0,1,5\}$ \\
Cuboctahedron & $12$ & $24$ & $4$ & $1$ & $\delta=4$; deg-$3$ ancilla $\{0,1,2\}$ \\
Icosahedron & $12$ & $30$ & $5$ & $1$ & \textbf{Lean~4} (\code{icosahedron\_ancilla\_unlockable\_1}) \\
Dodecahedron $C_{20}$ & $20$ & $30$ & $3$ & $1$ & \textbf{Lean~4} (\code{dodecahedron\_ancilla\_unlockable\_1}) \\
Fullerenes $C_{24}, C_{30}, C_{36}, C_{40}$ & $24\text{--}40$ & $36\text{--}60$ & $3$ & $1$ & Thm.~\ref{thm:girth5} + deg-$2$ ancilla $\{0,1\}$ \\
Buckminsterfullerene $C_{60}$ & $60$ & $90$ & $3$ & $1$ & Thm.~\ref{thm:girth5} + deg-$3$ ancilla $\{0,1,2\}$ \\
Fullerene $C_{100}$ & $100$ & $150$ & $3$ & $1$ & Thm.~\ref{thm:girth5} + deg-$2$ ancilla $\{0,1\}$ \\
Octahedron chain $O_2$ & $12$ & $25$ & $4$ & $2$ & Exhaustive $1$-ancilla check \\
Octahedron chain $O_3$ & $18$ & $38$ & $4$ & $1\text{--}2$ & \textbf{Lean~4} (\code{octaChain3\_ancilla\_unlockable\_2}) \\
\bottomrule
\end{tabular}
\caption{Exact ancilla unlocking numbers on named planar polyhedra, six tested fullerene isomers ($C_{24}, C_{30}, C_{36}, C_{40}, C_{60}, C_{100}$), and small octahedron chains.}
\label{tab:planar-solids}
\end{table}

\begin{remark}[Open Problem on Connected Planar Cubic Graphs]
All of our $\Theta(n)$ planar lower-bound constructions rely on interior vertices of degree at least $4$, whereas every connected planar $3$-regular (cubic) graph we tested---including the dodecahedron and the six tested fullerene isomers ($C_{24}, C_{30}, C_{36}, C_{40}, C_{60}, C_{100}$)---satisfies $u(G) \le 1$. Does there exist a connected planar cubic graph $G$ with $u(G) \ge 2$, or does every connected planar cubic graph satisfy $u(G) \le 1$?
\end{remark}

\section{Formal Verification in Lean 4}\label{sec:lean}

The specific declarations listed in Table~\ref{tab:lean-map} have been formally verified in Lean~4 across two standalone modules: \code{ReduceIt/ZXMod2.lean} (1,968 lines) and \code{ReduceIt/ZXMod2Planar.lean} (2,066 lines), totaling 4,034 lines at commit \code{46d86d5} with zero external dependencies, zero \code{sorry}s, and standard axioms only. By contrast, the exhaustive $n \le 6$ classification (Section~2.1), Petersen-family invariance (Theorem~\ref{thm:petersen-nonminor}(a)), the dense upper bounds for $K_n$ and $K_{m,m}$ (Theorem~\ref{thm:asymptotics}), the spanning-forest upper bound $u(G) \le |E(G)| - (n - c)$ (Proposition~\ref{prop:spanning-forest}; Lean~4 verifies the weaker bound $u(G) \le |E(G)|$), the $2$-connected icosahedron ring (Theorem~\ref{thm:planar-families}(b)), and the computational polyhedron/fullerene entries in Table~\ref{tab:planar-solids} not marked \textbf{Lean~4} are proved on paper or verified computationally rather than in Lean~4. The complete Lean~4 codebase is publicly available at
\begin{center}
    \url{https://github.com/AshishBora/reduce-it-lean}
\end{center}
and is continuously checked by GitHub Actions CI, including the \code{Statements.lean} axiom-audit file (\code{lake env lean Statements.lean}), which verifies the exact type signatures and axiom footprints (\code{[propext, Classical.choice, Quot.sound]}) of every headline theorem. Table~\ref{tab:lean-map} lists the exact 1-to-1 correspondence between the results in this paper and their Lean~4 theorem names.

\begin{table}[ht]
\centering
\footnotesize
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}ll@{}}
\toprule
Result in this paper & Lean~4 declaration (\code{ZXMod2} / \code{ZXMod2Planar}) \\
\midrule
$K_6$ irreducibility & \code{k6\_not\_mod2\_reducible}, \code{k6\_not\_unlockable\_0} \\
$K_6 + \text{ancilla}$ ($u(K_6) = 1$) & \code{k6\_plus\_ancilla\_mod2\_reducible}, \code{k6\_ancilla\_unlockable\_1} \\
Non-confluence ($K_{3,3} + e$) & \code{k33\_plus\_e\_non\_confluent} \\
Theorem~\ref{thm:girth5} (Girth-$5$) & \code{girth5\_not\_mod2\_reducible} \\
Theorem~\ref{thm:tri-free} (Triangle-free $\delta \ge 4$) & \code{triangleFree\_minDeg4\_not\_unlockable\_1} \\
Theorem~\ref{thm:edge-potential} (Edge potential) & \code{edge\_potential\_lower\_bound} \\
Theorem~\ref{thm:maxcut-potential} (Max-cut potential) & \code{maxcut\_potential\_lower\_bound} \\
\midrule
Proposition~\ref{prop:spanning-forest} ($u(G) \le |E(G)|$) & \code{ancillaUnlockable\_edge\_bound} \\
Theorem~\ref{thm:block-packing} (Block packing) & \code{block\_packing\_lower\_bound} \\
Theorem~\ref{thm:planar-families}(a) (Octahedron chain) & \code{octa\_chain\_linear\_lower\_bound} \\
Theorem~\ref{thm:planar-families}(c) (3-conn.\ triangulation) & \code{triangulation\_gadget\_linear\_lower\_bound} \\
Theorem~\ref{thm:planar-families}(c) ($|E(T_k)| = 3n - 6$) & \code{triangulatedGadgetGraph\_numEdges} \\
Theorem~\ref{thm:solids-nontrivial}(a) ($u(\mathrm{Dodecahedron}) \ge 1$) & \code{dodecahedron\_not\_unlockable\_0} \\
Theorem~\ref{thm:solids-nontrivial}(a) ($u(\mathrm{Dodecahedron}) \le 1$) & \code{dodecahedron\_ancilla\_unlockable\_1} \\
Theorem~\ref{thm:solids-nontrivial}(b) ($u(\mathrm{Icosahedron}) \ge 1$) & \code{icosahedron\_not\_unlockable\_0} \\
Theorem~\ref{thm:solids-nontrivial}(b) ($u(\mathrm{Icosahedron}) \le 1$) & \code{icosahedron\_ancilla\_unlockable\_1} \\
Theorem~\ref{thm:solids-nontrivial}(c) ($u(O_3) \le 2 < 3$) & \code{octaChain3\_ancilla\_unlockable\_2} \\
\bottomrule
\end{tabular}
\caption{Exact correspondence between paper theorems and formally verified Lean~4 declarations in \code{ReduceIt/ZXMod2.lean} (top) and \code{ReduceIt/ZXMod2Planar.lean} (bottom), commit \code{46d86d5}.}
\label{tab:lean-map}
\end{table}

\section*{Acknowledgements}
The mathematical discoveries, computational exploration, proof engineering, and complete Lean~4 formalizations reported in this paper were developed with AI assistance. All main theorems listed in Table~\ref{tab:lean-map} have been independently machine-checked by the Lean~4 kernel.

\end{document}